\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode\input{glyphtounicode}\pdfgentounicode=1\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\GL}{\mathrm{GL}_2(\R)}
\newcommand{\editiondate}{11 November 2026}
\newcommand{\papertitle}{An improved cubic centering-gap lower bound for symmetric decagons}
\hypersetup{pdftitle={\papertitle},pdfauthor={Robert Barritz}}
\PaperTitle{\papertitle}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{\editiondate}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We perturb a family of origin-symmetric decagons near the affine-regular
hexagon and determine its linear Banach--Mazur distance exactly. Conditional
on the stated hexagon and orientation results, we reduce the unrestricted
vertex index to a contact branch with one radial vertex on the decagon
and determine the centered minimum on a second branch. Along an explicit
path, writing \(\delta\) for the distance excess, the difference of the
minima is \(\delta^2/4+(21\sqrt2+2)\delta^3/32+O(\delta^{7/2})\).
This gives a lower bound for the intrinsic cubic limsup over symmetric
decagons and improves the earlier fixed-family coefficient by \(3/2-\sqrt2\).
\end{abstract}
\PaperAssuranceStatus{The results are provisional. A written proof
and AI manuscript reviews support the exact distance. The proof of
the minimum reductions and cubic bound uses the specified predecessor
results. Finite exact calculations check algebra and selected
threshold-path contact jets. Treating the results as established requires
further verification of the continuous arguments and, for the gap claims,
of the imported premises. Qualified human mathematical examination and
formal proof verification are undocumented.}

\section{The intrinsic cubic question}

For an origin-symmetric planar convex body \(K\), let
\(N_K(x)=\inf\{\rho>0:x\in\rho K\}\). Following Bezdek and Litvak \cite{bl},
the vertex index \(V(K)\) is the infimum of
\(\sum_{x\in\operatorname{vert}(P)}N_K(x)\) over convex polygons \(P\)
containing \(K\). Write \(W(K)\) for the same infimum over
origin-symmetric quadrilaterals. Let \(e_1=(1,0)\), \(e_2=(0,1)\) and
\(H=\conv\{\pm e_1,\pm e_2,\pm(1,1)\}\). We use the untranslated
linear convention
\[
 \delta(K)=d_{\mathrm{BM}}(K,H)-1
 =\inf\{\lambda-1:\ H\subseteq LK\subseteq\lambda H,\ L\in\GL,\ \lambda\ge1\}.
\]
The intrinsic cubic limsup considered here is
\begin{equation}\label{eq:limsup}
 C_{10}^{(3)}
 =\lim_{\varepsilon\downarrow0}\ 
   \sup_{\substack{K\ \text{origin-symmetric with ten extreme vertices}\\
                   0<\delta(K)<\varepsilon}}
       \frac{W(K)-V(K)-\delta(K)^2/4}{\delta(K)^3}.
\end{equation}

The finite-scale family of \cite[\S5.2]{finite} shows that the quadratic
term \(\delta^2/4\) can be exceeded. The exact minima for that family
give a cubic coefficient of \((53\sqrt2-46)/32\)
\cite[\S7]{witness}, in the exact metric of \cite[Theorem 1.1]{metric}.
Here two shape parameters let the metric sandwich and the active star
gauge approach their respective contact thresholds. The sandwich has six
exact constraints. Subtracting those constraints at the proposed map
rules out competing maps even if their displacement is much smaller
than the distance excess. For the vertex index, two opposite derivatives
cancel, so moving the radial vertices off their rays carries a linear
penalty. The product of their radii then selects the unrestricted
endpoint. We compare that optimized branch with the centered one and
approach both thresholds along a path that retains a positive gauge margin.

Use the constants
\[
 \begin{gathered}
  r=\sqrt2,\quad T=1+r,\quad G=2+r,\quad s_0=2-r,\quad \tau=r-1,\\
  C_*=3+2r,\qquad a_*=4+3r,\qquad b_*=\frac{33}{4}-5r .
 \end{gathered}
\]
For \(h>0\) set \(\gamma=G-ah\), \(s=s_0+bh\), \(m=\gamma-1+1/s\) and
\begin{equation}\label{eq:body}
 \begin{aligned}
 A&=\frac{1-h^2/(1-\gamma h)}{1+h},&
 D&=1+h-\gamma h A,& v&=(A,D),\\
 z&=(-s,1-s+smh),& w&=(-1+rh,\gamma rh),&
 K_{h;a,b}&=\conv\{\pm e_1,\pm v,\pm e_2,\pm z,\pm w\}.
 \end{aligned}
\end{equation}
The choice \((a,b)=(9,5/4)\) is the finite-scale family.
We consider fixed \(a\ge a_*\), \(b>b_*\), and also the path
\begin{equation}\label{eq:path}
 a=a_*,\qquad b=b_*+\sqrt h .
\end{equation}
A small-\(h\) range for a fixed pair may depend on that pair.

\begin{theorem}[Exact distance]\label{thm:metric}
In either regime, for all sufficiently small \(h>0\), \(K_{h;a,b}\)
is a genuine decagon and \(\delta(K_{h;a,b})=h\).
With \(M(x,y)=((1+h)x,\gamma h x+y)\), all maps realizing the
optimal sandwich are \(SM\) with \(SH=H\).
\end{theorem}

\paragraph{Premises for the index comparison.}
The hexagon and orientation inputs come from the author's provisional
AI-assisted preprints. The first premise uses the hexagon value that
corrects the equality at \(6\) asserted in \cite[Remark 2 after Theorem 4.1]{bl}.
\begin{description}
 \item[(H1)] \(V(H)=W(H)=C_*\) and every genuine enclosing pentagon of
 \(H\) costs at least \(6\). See \cite[Theorem 1.1 and \S5]{hex}.
 \item[(H2)] After cyclic labeling, every minimizing quadrilateral of
 \(H\) is in one of the three families \(R^j\overline P(Q,S)\),
 \(j=0,1,2\), where \(R(x,y)=(x-y,x)\), \(Q+S=T\), \(Q,S\ge1\), and
 \[
  \overline P(Q,S)=\bigl((T/r,S/r),(0,Q),(-T/r,-Q/r),(0,-S)\bigr).
 \]
 See \cite[Lemma 3.1]{oct}.
\end{description}
We also use the localized lower bounds for competing orientations from
the proof of \cite[Proposition 4.1]{nolinear}. Section~\ref{sec:orientation}
specifies the equations and the transfer to the present family.

With \(Z=Q+S\) and \(n_u=(-1+mh,1)\), use the contact formulas
\cite[\S3]{finite}
\begin{equation}\label{eq:contact}
 \begin{aligned}
 p(Q,S)&=
 \frac{\bigl(AS[(A-D)Q-1],\,DQ[1+(A-D)S]\bigr)}{AQ+DS-1},\\
 P(Q,S)&=\bigl(p(Q,S),-Qv,-p(S,Q),Sv\bigr),\\
 F_h(Q,S)&=Z+n_u p(Q,S)+n_u p(S,Q).
 \end{aligned}
\end{equation}
The ordered list \(P(Q,S)\) specifies the four vertices. A row such as
\(n_u\) acts by evaluation on a column vector. The dependence of \(F_h\)
on \(a,b\) is suppressed.

\begin{theorem}[Exact minima and expansion]\label{thm:indices}
Assume H1, H2 and the stated orientation bounds. For a fixed sufficiently
small closed interval \(I\) about \(T\) and all sufficiently small \(h>0\)
in either regime,
\begin{equation}\label{eq:minima}
 \begin{aligned}
 V(K_{h;a,b})&=\min_{Z\in I}F_h(1,Z-1),\\
 W(K_{h;a,b})&=\min_{Z\in I}F_h(Z/2,Z/2).
 \end{aligned}
\end{equation}
Both scalar minima are attained at unique interior radii. For fixed
\(a,b\) in the stated region the gap is
\begin{equation}\label{eq:gap}
 \begin{aligned}
 W(K_{h;a,b})-V(K_{h;a,b})&=\frac{h^2}{4}+c(a,b)h^3+O(h^4),\\
 c(a,b)&=\frac{53r-46}{32}-\frac{s_0}{8}(a-9)
                             -\frac G8(b-5/4).
 \end{aligned}
\end{equation}
On \eqref{eq:path} the gap is \(h^2/4+(21r+2)h^3/32+O(h^{7/2})\).
\end{theorem}

\begin{corollary}\label{cor:bound}
Under the premises of Theorem~\ref{thm:indices},
\[
 C_{10}^{(3)}\ \ge\ \frac{21\sqrt2+2}{32}
       \ \approx\ 0.9905776503 .
\]
\end{corollary}

\section{The decagon and the exact metric}\label{sec:metric}

\subsection{The ten vertices}
The successive rays \(e_1,v,e_2,z,w,-e_1\) have determinants with
leading terms \(1,1,s_0,1-s_0,Grh\). The first two interior rays are in
the closed first quadrant and the next two in the second quadrant. The
determinants order them within those quadrants. Thus the sides lie in
successive radial sectors and the polygon through the ten listed
points is simple. The turns at \(v,e_2,z,w,-e_1\) have leading terms
\(1,s_0,\tau h,G(1-s_0)h,rh\). For the three vanishing turns the exact
expressions are, respectively,
\[
 \begin{split}
 &sh\bigl(m-(\gamma-1)r-rmh\bigr),\\
 &rh\bigl((\gamma-1)(1-s)-smh\bigr),\\
 &rh\bigl(D+\gamma(1-A)\bigr).
 \end{split}
\]
Here \(m\) tends to \(m_0=T+1/s_0=G+r/2\). The turns are positive,
so the polygon is strictly convex. All these expansions are uniform on
bounded closed parameter rectangles. Throughout the proof we work on
such a rectangle containing the fixed pair or the path under
consideration, and allow it to include \(b=b_*\).

\subsection{The exact sandwich}
Let \(B_h=MK_{h;a,b}\) and \(\sigma=(1+h)s\). We label its five
generators up to sign by
\begin{equation}\label{eq:images}
 \begin{aligned}
 E&=(1+h,\gamma h),&
 C&=(1-h^2/(1-\gamma h),\,1+h),& U&=e_2,\\
 J&=(-\sigma,1+h-\sigma),&
 D_w&=((1+h)(1-rh),-\gamma(\tau h+rh^2)).
 \end{aligned}
\end{equation}
They are the images of \(e_1,v,e_2,z,-w\), respectively.
The point \(e_1\) lies on \([E,D_w]\) with weight \(1/[r(1+h)]\)
on \(D_w\), and \((1,1)\) lies on \([E,C]\) with weight
\((1-\gamma h)/(1+h-\gamma h)\) on \(C\). Both weights are
strictly between zero and one. With \(U=e_2\) this gives \(H\subseteq B_h\).

The outer gauge is \(N_H(x,y)=\max(|x|,|y|,|y-x|)\).
Three strips have exact contacts
\[
 E_x=C_y=J_y-J_x=1+h.
\]
The potentially tight split strip has
\begin{equation}\label{eq:splitstrip}
 (D_w)_x-(D_w)_y=1+h+(G-a\tau)h^2-arh^3.
\end{equation}
It is below \(1+h\) for \(a\ge a_*=G/\tau\), including at the
threshold because the cubic term is negative. The \(x\)-coordinate
of \(D_w\) has first coefficient \(1-r<1\), and its \(y\)-coordinate is
\(O(h)\). At \(E\), \(E_x-E_y=1+(1-\gamma)h<1+h\) and \(E_y=O(h)\).
At \(C\), \(C_x<1\) and \(C_y-C_x=O(h)\). Both coordinate strips at \(J\)
have strict limiting slack, and the strips at \(U\) are bounded by one.
This gives \(B_h\subseteq(1+h)H\).

Three forms supporting \(B_h\) at value one are
\begin{equation}\label{eq:inner}
 u_1=(1,-1/\gamma),\qquad u_2=(-h/C_x,1),\qquad
 u_3=(-1+h/\sigma,1).
\end{equation}
The first takes value one at \(E,D_w,e_1\), with strict limiting
slack in absolute value at \(C,U,J\). The second takes value one at
\(C,U=e_2\), with strict limiting slack at the other generators.
The third takes value one at \(J,U\) and has strict limiting slack
at \(C\). Its values at \(-E,-D_w\) are
\(1-m_0h+O(h^2)\) and \(1+(1-1/s_0)h+O(h^2)\), respectively.
Both first coefficients are negative. This verifies \eqref{eq:inner}
through \(a=a_*\).

\subsection{Rigidity under arbitrary map displacement}
We use the contact-cone argument of \cite[Theorem 1.1]{metric} with
the exact incidences above. Suppose arbitrarily small \(h>0\)
admit a map \(L\) with \(H\subseteq LK_{h;a,b}\subseteq(1+h)H\) for which
\(LM^{-1}\) is outside the symmetry group of \(H\). Choose a sequence
of such maps and put \(B_j=B_{h_j}\), \(T_j=L_jM_j^{-1}\). The maps
\(T_j\) and their inverses are bounded by the common inner and outer
balls and the two inclusions. A subsequence converges to an invertible
\(S\) with \(SH=H\). This symmetry preserves the gauge of \(H\), so
\(U_j=S^{-1}T_j\) still satisfies the same sandwich on \(B_j\).
It tends to \(I\), and every \(U_j\) differs from \(I\).
Pass to a subsequence on which
\[
 \frac{U_j-I}{\|U_j-I\|}\longrightarrow
 X=\begin{pmatrix}x&y\\ z'&t\end{pmatrix},\qquad \|X\|=1.
\]
Subtract the exact outer contact values at \(E,C,J\) in the three
strip inequalities for \(U_j B_j\). For the inner constraints use
\(U_j^{-1}e_1,U_j^{-1}e_2\in B_j\) in \eqref{eq:inner}
and subtract their exact values at \(I\). Divide by \(\|U_j-I\|\).
Since \(U_j^{-1}=I-(U_j-I)+O(\|U_j-I\|^2)\), the six limiting rows are
\begin{equation}\label{eq:cone}
 \begin{gathered}
 x\le0,\qquad z'+t\le0,\qquad
 s_0(x-z')+(1-s_0)(t-y)\le0,\\
 z'\le Gx,\qquad t\ge0,\qquad t-y\ge0.
 \end{gathered}
\end{equation}
The third outer row forces \(x-z'=t-y=0\), since
\(x-z'\ge(1-G)x\ge0\). Then \(x=z'=0\) by \(z'\le Gx\) and
\(x\le0\), and \(t=y=0\) by the two remaining inequalities.
This contradicts \(\|X\|=1\). The subtraction uses the exact finite
\(h_j\) values and divides only by the map displacement.

It follows that, eventually, every admissible map for a factor at most
\(1+h\) is in \(\{SM:SH=H\}\). Each such map has outer factor
exactly \(1+h\) by the contact at \(E\). A smaller infimum would give
an admissible map at a strictly smaller factor by the definition of
infimum. This proves Theorem~\ref{thm:metric}.

\section{Reduction of the actual minima}\label{sec:indices}

\subsection{Localization}
The five facet forms, up to sign, are
\[
 n_0=(1,(1-A)/D),\quad n_1=((1-D)/A,1),\quad
 n_u=(-1+mh,1),\quad n_\ell,\quad n_4=(-1,1/\gamma),
\]
where \(n_\ell\) takes value one at \(z,w\). They are obtained from
the five consecutive sides in Section~\ref{sec:metric}.
Write \(N=N_{K_{h;a,b}}\) for the maximum of the signed forms.

The centered trial in Section~\ref{sec:feasible} tends in cost to
\(C_*<6\). Each extreme vertex of an enclosure has gauge at least one.
Enclosing triangles also cost at least six by the barycentric argument
of \cite[\S2]{hex}. Thus near-minimizing sequences for \(V\) may be
restricted to four or five vertices. A common outer radius of the
bodies bounds the Euclidean lengths of all bounded-cost vertices.
Taking limits of the vertex lists preserves containment. Deleting
redundant slots can only lower the cost, so \(V\) is attained.
The same compactness applies to \(W\). A centered four-slot limit
containing the body is two opposite pairs spanning the plane, so all
four slots are extreme.

The gauges converge uniformly on bounded sets as the bodies tend to
\(H\), by the common inball. Along a sequence of minimizers with
\(h\downarrow0\), a redundant limiting slot, including a merged
vertex, would save at least one unit of the limiting cost when deleted.
This contradicts \(V(H)=C_*\). A genuine limiting pentagon contradicts
H1 as well. Thus all minimizing sequences as \(h\downarrow0\) localize,
after cyclic labeling and passage to a subsequence, to the complete
quadrilateral families of H2. Their three orientations are labeled by
\(j=0,1,2\) as there. In orientation \(2\), the diagonal orientation,
the limiting radial slots are \(-Q(1,1)\) and \(S(1,1)\).

\subsection{Why the unrestricted minimum uses an endpoint}\label{sec:cusp}
We expand the argument of \cite[\S\S3--4]{witness} on the diagonal
orientation. For an arbitrary nearby actual quadrilateral write its
vertices counterclockwise as \((p,q,\widetilde p,t)\), with \(q,t\)
in the radial slots. Use \(Q=-(q_x+q_y)/(A+D)\),
\(S=(t_x+t_y)/(A+D)\) and
\(\xi=(n_0-n_1)q\), \(\zeta=(n_0-n_1)t\). The inverse coordinates are
\begin{equation}\label{eq:radial}
 q=-Qv+d_h\xi(1,-1),\qquad t=Sv+d_h\zeta(1,-1),\qquad
 d_h=\frac{AD}{(A+D)(A+D-1)} .
\end{equation}
The local gauge forms at \(q\) give
\(Q-A\xi/(A+D)\) and \(Q+D\xi/(A+D)\).
At \(t\) they give \(S+A\zeta/(A+D)\) and \(S-D\zeta/(A+D)\).
All the other signed facets have a strict limiting gap uniformly on
the compact equality segment. For small \(h\) the two weights
\(A/(A+D),D/(A+D)\) lie in \([1/3,2/3]\). Consequently
\begin{equation}\label{eq:penalty}
 N(q)+N(t)\ge Q+S+\tfrac13(|\xi|+|\zeta|),\qquad
 (1-Q)_+\le|\xi|,\quad (1-S)_+\le|\zeta|.
\end{equation}
The last two inequalities follow from \(N(q),N(t)\ge1\) and the
upper gauge bounds \(N(q)\le Q+|\xi|\), \(N(t)\le S+|\zeta|\).

The inward side tests at \(-e_1,e_2\) give \(U(q,t)p\ge d(q,t)\)
componentwise, where
\begin{equation}\label{eq:sidematrix}
 U(q,t)=\begin{pmatrix}q_y&-q_x-1\\1-t_y&t_x\end{pmatrix},
 \qquad d(q,t)=\binom{-q_y}{t_x}.
\end{equation}
Write \(\pi(q,t)=U(q,t)^{-1}d(q,t)\).
At \(h=\xi=\zeta=0\) the determinant is \(1-Z\) and the two
weights expressing \(n_u=(-1,1)\) as a combination of the rows
are both \(1/(Z-1)>0\). This persists on a fixed neighborhood of
the full equality segment, including its endpoints. Hence
\begin{equation}\label{eq:relax}
 N(p)\ge n_u\pi(q,t),\qquad
 N(\widetilde p)\ge n_u\pi(-t,-q).
\end{equation}
These inequalities use the form \(n_u\) as a lower bound for the
gauge. They apply even when the intersecting sides in the relaxed
comparison would fail another containment test.

\paragraph{Cancellation of the two transverse derivatives.}
At \(h=\xi=\zeta=0\) let \(L=Z-1\) and \(\alpha=(Q-S)/L\).
The first intersection is \((-S,Q)/L\) and \(d_h=1/2\).
Differentiating \(U\pi=d\) with \(Q,S\) fixed, the two rows of
\(dd-(dU)\pi\) are \((1+\alpha)d\xi/2\) and
\((1-\alpha)d\zeta/2\). The dual weights in \eqref{eq:sidematrix}
give the two star differentials
\begin{equation}\label{eq:cancel}
 \begin{aligned}
 d(n_u\pi(q,t))&=\frac{(1+\alpha)d\xi+(1-\alpha)d\zeta}{2L},\\
 d(n_u\pi(-t,-q))&=\frac{-(1-\alpha)d\zeta-(1+\alpha)d\xi}{2L}.
 \end{aligned}
\end{equation}
The second expression uses \((S,Q,-\zeta,-\xi)\) in place of
\((Q,S,\xi,\zeta)\). Both derivatives of the sum vanish at zero.
By uniform continuity of the rational expressions on the compact
limiting segment, take an outer neighborhood on which the two
derivatives of the sum have magnitude at most \(1/6\). Take a
smaller neighborhood so the entire segment from
\((\xi,\zeta)\) to \((0,0)\) stays in the outer neighborhood.
All margins and these choices are uniform for bounded \(a,b\).
At \((0,0)\) the intersections are the contact formulas in
\eqref{eq:contact}. Integrating the derivative bounds and using
\eqref{eq:penalty} therefore gives
\begin{equation}\label{eq:lower}
 \operatorname{cost}(p,q,\widetilde p,t)
 \ \ge\ F_h(Q,S)+\tfrac16(|\xi|+|\zeta|).
\end{equation}

At fixed \(Z\) the derivative of \(F_h\) in \(QS\) is positive
and \(O(h^2)\) near \(T\), as shown in Section~\ref{sec:expansion}.
The difference \(QS-(Z-1)=(Q-1)(S-1)\) is nonnegative if both
radii are at least one. If \(Q<1\), then \(S>1\) since \(Z>2\),
and the possible saving relative to \(F_h(1,Z-1)\) is bounded by
\(Ch^2(1-Q)\) because \(S\) stays bounded. By \eqref{eq:penalty}
and \eqref{eq:lower}, the transverse cost absorbs it for small \(h\).
Exchanging \(Q,S\) gives the bound when \(S<1\).
Thus the lower bound \(F_h(1,Z-1)\) holds for every nearby actual
quadrilateral. For a centered quadrilateral \(t=-q\) gives
\(Q=S=Z/2\), and \eqref{eq:lower} directly gives
\(F_h(Z/2,Z/2)\).

\subsection{Transfer of the competing orientation bounds}\label{sec:orientation}
Deleting the insertion pair \(\pm z\) leaves a body at Hausdorff
distance \(O(h^2)\) from the fixed octagon
\[
 K_h^0=\conv\{\pm e_1,\pm e_2,\pm(1-h,1-Th),
                       \pm(-1+rh,2Th)\}.
\]
Indeed \(A=1-h+O(h^3)\), \(D=1-Th+(G+a)h^2+O(h^3)\), and
\(\gamma rh=2Th+O(h^2)\). The common inball implies
\(K_h^0\subseteq(1+Ch^2)K_{h;a,b}\) for a fixed \(C\).
Dilating any localizing enclosure by this factor gives an enclosure
of \(K_h^0\) in the same limiting orientation.

To transfer the costs, compare the gauges along a sequence in one
of the other two orientations. Use the old forms in \cite[(14)]{nolinear}.
At the star slots the unique
limiting unsigned form is an axis form. The corresponding old
and new forms differ by \(O(h^2)\). At the radial slots near \(e_2\),
the old adjacent forms compare with \(n_1,n_u\). Their differences
are \(O(h^2)\) for the first and \(O(h)\) only in the \(x\)-coefficient
for the second. Near \(-e_1\), compare with \(-n_0,n_\ell,n_4\).
The first difference is \(O(h^2)\). Incidence at \(w\), together
with \((n_\ell)_y=1+O(h)\), gives the same \(x\)-coefficient
\(-1+Gh+O(h^2)\) as the corresponding old form. The short form
changes from \((-1,1/G)\) to \((-1,1/\gamma)\). The last two differences
are therefore \(O(h)\) only in the transverse coefficient up to
\(O(h^2)\). Negation covers the opposite slots.
For each radial slot \(q\), if \(q_\perp\) is the vanishing
coordinate of that slot, the difference in the direction needed
for the lower bound is
\[
 N_{K_h^0}(q)-N(q)\ \le\ O(h^2)+O(h)|q_\perp|=o(h).
\]
This estimate covers the full range of limiting radial multipliers.
The dilation changes the bounded old costs by \(O(h^2)\). Hence the
old cost of the dilated enclosure is at most the new cost plus
\(o(h)\). This comparison follows the fixed-family transfer in
\cite[\S5]{witness} and the directional estimate in
\cite[\S4.2, (4.3)]{finite}.

The old octagon is \cite[(13)]{nolinear} with fixed splitting coefficients
\((\alpha,\beta,\gamma_0,\delta_0)=(-1,-T,r,2T)\), so
\(0<\gamma_0<\delta_0\). For \(j=0,1\), the proof of
\cite[Proposition 4.1]{nolinear} gives a fixed neighborhood
\(\mathcal N_j\) of the orientation-\(j\) family and constants
\(h_0,C_0>0\). For every \(0<h<h_0\) and every actual quadrilateral
\(P'\supseteq K_h^0\) with cyclic vertex list in \(\mathcal N_j\),
\[
 \operatorname{cost}_{K_h^0}(P')\ge C_*+\kappa_j h-C_0 h^2 .
\]
The quadrilateral-level scope follows from Lemma 3.1, the sentence
after (20), and the clipping paragraph in \S4.2 of \cite{nolinear}.
Equations (18) and (20) retain both star contact alternatives in
orientation zero. Equations (21) and (22) clip the full corner and
gauge lower objective in orientation one. Equations (11) and (12)
control arbitrary drift of the total radius. All these bounds apply
before minimization, so they apply to the dilated enclosures here.
With \(B=T/2\), the signs \(\delta_0-B\gamma_0>0\) and
\(2\gamma_0-\delta_0<0\) give
\[
 \begin{aligned}
 \kappa_0&=B[-\alpha+2\beta+2(\delta_0-B\gamma_0)]=BT,\\
 \kappa_1&=B[2\alpha-\beta+(2\gamma_0-\delta_0)]=B(r-3).
 \end{aligned}
\]
Combining the old lower estimate with the gauge comparison gives
\(\operatorname{cost}_{K_{h;a,b}}(P)\ge C_*+\kappa_j h-o(h)\)
along each localizing sequence \(P\) in orientation \(j\).
The centered diagonal trial has coefficient \(-BT\)
by \eqref{eq:radialdrift}. Thus the two competing first-order
gaps are \(2BT=C_*\) and \(B(r-3+T)=1\). A minimizing
sequence in either orientation would contradict its positive
gap. The transfer applies also to centered minimizers and is
uniform along \eqref{eq:path}.

\subsection{Scalar optimization and matching enclosures}\label{sec:feasible}
On a sufficiently small closed interval \(I\) about \(T\), the
two analytic functions \(F_h(1,Z-1)\) and \(F_h(Z/2,Z/2)\) have
the same constant and first-order functions
\begin{equation}\label{eq:radialdrift}
 F_0(Z)=Z+\frac{2Z}{Z-1},\qquad
 f_1(Z)=\frac{Z[G-m_0(Z-1)]}{(Z-1)^2}.
\end{equation}
Here \(F_0'(T)=0\), \(F_0''(T)=r\), and
\(-f_1'(T)/r=z_*=T^2/4\). On shrinking \(I\), strict convexity
persists and the derivatives at the endpoints retain opposite
signs. The two unique interior minimizers \(Z_e,Z_c\) therefore
have \(Z_e,Z_c=T+z_*h+O(h^2)\). The stationarity equation gives
this expansion uniformly on bounded closed parameter rectangles.
For \(Z_*=T+z_*h\), Taylor expansion about each of its own
stationary points gives
\begin{equation}\label{eq:reopt}
 F_h(1,Z_e-1)=F_h(1,Z_*-1)+O(h^4),\qquad
 F_h(Z_c/2,Z_c/2)=F_h(Z_*/2,Z_*/2)+O(h^4).
\end{equation}

We verify \(P(1,Z_e-1)\) and \(P(Z_c/2,Z_c/2)\) as actual enclosures.
The four anchor incidences at \(\pm e_1,\pm e_2\) hold exactly by
\eqref{eq:contact}. At \(h=0\) the adjacent corners at \(-e_1\)
have opposite \(y\)-signs, and at \(e_2\) they have opposite \(x\)-signs.
The same applies after negation and exchange. Thus all four anchors
remain inside their respective sides, and the origin is inside the
quadrilateral. The points \(\pm v\) lie on the segments from the
origin to their corresponding radial vertices, since both \(Q,S\ge1\).
The quadrilaterals are genuine in the limit. The inserted points tend to interior points
of edges joining two anchors that touch distinct sides. Their
containment tests have strict limiting slack. The only extra
potentially tight tests are the ones at \(w,-w\) from the
split. The inward determinant for \(w\) on \([p(Q,S),-Qv]\) is
\[
 \frac{ArZh\{\gamma-Q(\gamma A-D)\}}{AQ+DS-1}.
\]
Negation and exchange give the other test. The resulting cap
on each radius is
\[
 Q,S\ \le\ \frac{\gamma}{\gamma A-D}
 =r+\frac{G+a}{T^2}h+O(h^2).
\]
All other split tests have strict limiting slack. The cap has
fixed slack for the centered radii and the short endpoint radius.
Its first-order slack for the large endpoint radius is
\((G+a)/T^2-z_*\ge(5-2r)/4>0\) when \(a\ge a_*\).

For both stars the only limiting gauge competitors, using
opposite signs as appropriate, are \(n_u,n_\ell\). Since both
equal one at \(z\), \(n_u-n_\ell=k(z_y,s)\). Evaluating at \(w\)
gives \((n_u-n_\ell)w=-rh/2+O(h^2)\), while
\((z_y,s)w\to-\tau\). Hence \(k=Gh/2+O(h^2)>0\).
At \(h=0\) the value of \((z_y,s)p(Q,S)\) is
\((s_0Q-\tau S)/(Z-1)\).
It is positive at both centered stars and at the exchanged endpoint
star. At the remaining star put \(Q=1\) and
\(S=Z_e-1=r+z_*h+O(h^2)\). Expanding its numerator gives
\begin{equation}\label{eq:star}
 \begin{aligned}
 &z_y AS[(A-D)Q-1]+sDQ[1+(A-D)S]\\
 &\hspace{2em}=(Tb-\tau z_*+2-3r)h+O(h^2)
              =T(b-b_*)h+O(h^2).
 \end{aligned}
\end{equation}
The denominator tends to \(r\), and thus
\[
 (n_u-n_\ell)p(1,Z_e-1)=\frac{T^2}{2}(b-b_*)h^2+O(h^3).
\]
The rational denominators and scalar curvature stay away from zero
on a rectangle through \(b=b_*\), so the error bound extends to that
threshold before imposing the sign test. Along \eqref{eq:path} the
margin is
\begin{equation}\label{eq:pathmargin}
 (n_u-n_\ell)p(1,Z_e-1)=\frac{T^2}{2}h^{5/2}+O(h^3)>0 .
\end{equation}
It is also positive for each fixed \(b>b_*\) and small enough \(h\).
Thus the actual star gauges select \(n_u\) at the two optimized
radii, and the radial gauges equal \(Q,S\) by homogeneity.
The feasible costs match the lower bounds. This establishes
\eqref{eq:minima}.

\section{The cubic coefficient}\label{sec:expansion}

\subsection{The effect of the two shape parameters}
Let \(\Pi=QS\), \(\ell=A-D\) and \(\theta=1-mh\).
Adding the two fractions in \eqref{eq:contact} gives
\begin{equation}\label{eq:product}
 \begin{aligned}
 F_h&=Z+\frac{N_0+N_1\Pi}{D_0+D_1\Pi},\\
 N_0&=Z^2(\theta A^2+D^2)-Z(\theta A+D),&
 N_1&=(A+D)Z\ell(D-\theta A),\\
 D_0&=ADZ^2-(A+D)Z+1,& D_1&=\ell^2 .
 \end{aligned}
\end{equation}
The denominator stays away from zero on the neighborhood in
Section~\ref{sec:cusp}, including the interval of products used in
the comparison. Since \(N_1,D_1=O(h^2)\),
\[
 \partial_\Pi F_h
 =\frac{N_1D_0-N_0D_1}{(D_0+D_1\Pi)^2}
 =h^2k_2(Z)+h^3k_3(Z)+O(h^4)
\]
uniformly for bounded \(\Pi\). In particular the terms through
cubic order are independent of \(\Pi\). The quadratic term is
\begin{equation}\label{eq:k2}
 k_2(Z)=\frac{2Z[r(m_0-r)(Z-1)-2]}{(Z-1)^3},\qquad
 k_2(T)=T^2,\qquad k_2'(T)=-G.
\end{equation}
Thus the derivative is positive and \(O(h^2)\) on a fixed neighborhood
of \(T\), as used in Section~\ref{sec:cusp}.

To obtain the parameter dependence of \(k_3\), write
\[
 \ell=rh+u h^2+O(h^3),\quad u=-G-a,\qquad
 m=m_0+m_1h+O(h^2),\quad m_1=-a-b/s_0^2 .
\]
The cubic coefficients of \(N_1,D_1\) are
\[
 Zr[-2m_0-G(m_0-r)]+2Z[r(m_1-u)+u(m_0-r)]
 \quad\text{and}\quad 2ru .
\]
The constant and first-order coefficients of \(N_0,D_0\) are
independent of \(a,b\). At \(Z=T\), their constant coefficients
are \(2Tr\) and \(2\), respectively. Substitution in the derivative
in \eqref{eq:product} gives
\[
 \partial_a k_3(T)=-G/2,\qquad \partial_b k_3(T)=-G/s_0^2 .
\]
The benchmark at \((9,5/4)\) is \(k_3(T)=-35G/8\)
from \cite[\S5.2]{finite} and \cite[\S7]{witness}.

\subsection{Subtracting the separately optimized costs}
At \(Z=Z_*=T+z_*h\), integrate \(\partial_\Pi F_h\) from the
endpoint product \(Z_*-1\) to the centered product \(Z_*^2/4\).
Their difference is
\[
 \frac{(Z_*-2)^2}{4}=\frac{\tau^2}{4}+\frac{\tau z_*}{2}h+O(h^2).
\]
The leading coefficient is \(T^2\tau^2/4=1/4\). By
\eqref{eq:reopt} separate reoptimization changes each cost by
\(O(h^4)\). The parameter slopes of the cubic coefficient are
therefore \(-\tau^2G/8=-s_0/8\) and
\(-\tau^2G/(4s_0^2)=-G/8\).
The benchmark in \cite[\S7]{witness} yields \(c(a,b)\) in
\eqref{eq:gap}. This completes Theorem~\ref{thm:indices} for
fixed \(a,b\).

At the two thresholds the affine expression \(c(a,b)\) increases
over its benchmark by
\[
 \frac{s_0(9-a_*)+G(5/4-b_*)}{8}=\frac32-r .
\]
The path \eqref{eq:path} keeps the strip slack in
\eqref{eq:splitstrip} and the gauge slack in \eqref{eq:pathmargin}.
The scalar and product estimates are uniform along it. The drift
in \(c(a,b)\) contributes \(O(h^{7/2})\) to the gap, so
\[
 W(K_{h;a,b})-V(K_{h;a,b})
   =\frac{h^2}{4}+\frac{21r+2}{32}h^3+O(h^{7/2}).
\]
By Theorem~\ref{thm:metric}, these genuine decagons have
\(\delta=h\). They give Corollary~\ref{cor:bound} by
\eqref{eq:limsup}.

\Needspace{11\baselineskip}
\section{Scope, further extensions, and assurance}\label{sec:assurance}

\paragraph{Scope and further directions.}
The exact metric and minima apply on sufficiently small intervals for
the stated fixed pairs and along \eqref{eq:path}. Below \(a_*\) the
displayed metric map violates the split strip, and below \(b_*\) the
other gauge wins at the near-tied endpoint star. The fixed equality
case \(b=b_*\) requires a higher-order sign test. These contact
thresholds describe the construction. An effective cutoff and the
sharp upper value of \(C_{10}^{(3)}\) remain open. The cubic upper
estimate of \cite[Corollary 1.2]{edge} gives finiteness at its stated
conditional scope and is separate from the lower-bound proof.

\paragraph{Research standard, status and verification.}
These provisional analytic candidates follow the author's own published
\emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2 \cite{aimr}, and its
organization and readability companion \cite{guide}. The distance uses
the exact contact inequalities and compactness. The minimum reductions
and cubic bound additionally use H1, H2 and the cited orientation
bounds. The companion report and Public Research Assurance Record map
these dependencies and the finite checks to each claim.

\paragraph{AI assistance and actual human assessment.}
The author directed the research, selected the target and is responsible
for the manuscript and corrections. Codex developed the geometry and
minimization arguments, wrote the original checker and drafted the paper.
ChatGPT reviewed a pre-manuscript proof note with prior project context
visible and three same-model subtasks. That review supplied the two
additional bundled checkers. ChatGPT also reviewed the 10 November
manuscript. Claude (Anthropic) provided adversarial AI review of that
manuscript and conducted the fresh-context exposition and disclosure
assessment. The companion report gives the scopes and findings.
The author's extent of technical examination, qualified human mathematical
examination and formal proof verification are undocumented.

\paragraph{Tools and supporting material.}
The replay uses Python and SymPy for exact algebra and \texttt{mpmath}
for supplementary high-precision tests. It runs offline with the
bundled dependencies. The compactness, uniform comparison and
optimization arguments are given in the paper. The accompanying support
archive is
\par\smallskip\noindent{\small
\nolinkurl{PLANAR_DECAGON_CUBIC_CONTACT_SUPPORT_V1_20261111.zip}}.
\par\smallskip\noindent
Its \texttt{README.md} gives the entry points. The Verification and
Reproducibility Report is at
\par\smallskip\noindent{\small
\nolinkurl{report/PLANAR_DECAGON_CUBIC_CONTACT_VERIFICATION_REPORT_V1_20261111.pdf}}.

\paragraph{Reuse and corrections.}
Original material is offered under CC0 1.0. Third-party material retains
its own terms. Please identify the edition and affected statement when
reporting a correction at \url{https://tally.so/r/XxVr7O}. Released
editions are preserved and substantive corrections are linked to the
affected edition under the procedure in \cite{aimr}.

\Needspace{19\baselineskip}

\end{document}